\documentclass[11pt]{article}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref,xcolor}
\definecolor{ink}{HTML}{155866}
\hypersetup{colorlinks=true,urlcolor=ink}
\newcommand\head[1]{\noindent{\color{ink}\small\bfseries SULTAN ZHANAKHMETOV\hfill #1}\par\smallskip\hrule\bigskip}
\newcommand\G{\Gamma_p}

\newcommand\Z{\mathbb Z}
\newcommand\bN{\binom{h}{m}}
\begin{document}
\begin{center}
{\LARGE\bfseries A three-parameter supercongruence and\\[4pt] a proof of Zhi-Hong Sun's Conjecture 5.1}\par
\medskip
{\large Sultan Zhanakhmetov}
\end{center}
\begin{abstract}
For primes \(p\ge5\) we evaluate a truncated \({}_3F_2(1)\) modulo \(p^3\) when its three upper parameters vary independently in \(1/2+p\Z_p\) and both lower parameters equal one. The three-parameter formula and Sun's conjecture follow by interpolation from Theorems 5.1 and 6.1 of Pan, Tauraso and Wang. We give both this deduction and an independent proof using the parity of Legendre polynomials, Dixon's identity and a supercongruence of Long and Ramakrishna. Two specializations prove Zhi-Hong Sun's Conjecture 5.1 and give a congruence for the sequence A186375 at index \((p-1)/2\). We also obtain exact valuations of two Hankel determinants of binomially weighted Euler numbers.
\end{abstract}
{\small\textbf{MSC 2020.} Primary 11A07. Secondary 11B65, 11B68, 33C20.\\
\textbf{Keywords.} Supercongruences, Apéry-like numbers, Euler numbers, Hankel determinants.}
\section*{1. Statement and normalization}
Sun obtained a congruence modulo \(p^2\) for \(G_{(p-1)/2}\) in [1, Theorem 2.2] and [4, Theorem 3.7]. We prove the refinement proposed in [2, Conjecture 5.1, p.~37] and recover it in Section 4 from a formula for three independent shifts.

Both Theorem 1 and the more general Theorem 2 follow by quadratic interpolation from two one-parameter congruences of Pan, Tauraso and Wang [9, Theorems 5.1 and 6.1]. We explain this deduction in Section 4. Our direct proof is independent of [9]. Its only external supercongruence is [3, Theorem 3]. We also use the local gamma expansion [3, Theorem 14].

Write \(h=(p-1)/2\), \(m=\lfloor p/4\rfloor\) for a prime \(p\ge5\). Define
\[
 G_n=\sum_{k=0}^n4^k\binom{2n-2k}{n-k}^{\!2}\binom{2k}k,\qquad
 \operatorname{sech}t=\sum_{n\ge0}E_n t^n/n!.
\]
\textbf{Theorem 1.} For every prime \(p\ge5\),
\[
\boxed{\displaystyle G_h\equiv
\begin{cases}
2^{p-1}\bN^2(1-p^2E_{p-3}/6),&p=4m+1,\\[3pt]
p^2/(3\bN^2),&p=4m+3
\end{cases}\pmod {p^3}.}
\]
By [1, Theorem 2.1], for \(J_n:=16^{-n}G_n\) we have
\[
 J_h=\sum_{k=0}^h(-1)^k\binom hk\binom{2k}k^2 16^{-k}.
\]
Put \(T=\sum_{k=0}^h\binom{2k}k^3/64^k\). By Long and Ramakrishna
[3, Theorem 3], with Morita's gamma function,
\begin{equation}
 T\equiv\begin{cases}
 -\G(1/4)^4,&p=4m+1,\\
 -p^2\G(1/4)^4/16,&p=4m+3
 \end{cases}\pmod {p^3}.
\end{equation}
The terms with \(h<k<p\) in their truncation vanish modulo \(p^3\).
\newpage
\head{02 \quad SYMMETRIC INTERPOLATION}
\section*{2. A symmetric interpolation}
Let \(d=p/2\). With rising factorials, form the symmetric polynomial
\[
 F(X,Y,Z)=\sum_{k=0}^h
 \frac{(1/2+X)_k(1/2+Y)_k(1/2+Z)_k}{(k!)^3}\in\Z_p[X,Y,Z].
\]
Then \(F(0,0,0)=T\), \(F(-d,0,0)=J_h\). For inputs in \(p\Z_p\),
\begin{equation}
 F\equiv T+L(X+Y+Z)+A(X^2+Y^2+Z^2)+B(XY+YZ+ZX)\pmod {p^3}.
\end{equation}
Indeed the denominators involve only powers of \(2\) and factorials of integers less than \(p\).

Let \(P_h\) be the Legendre polynomial with \(P_h(1)=1\).
For \(0<c<1\), termwise integration gives
\[
 F(-d,d,c-1/2)=\frac{\int_0^1 P_h(1-2t)t^{c-1}(1-t)^{-c}\,dt}
 {\mathrm B(c,1-c)} .
\]
Indeed \(1/2-d=-h,\ 1/2+d=h+1\), and the normalized moment of \(t^k\)
is \((c)_k/k!\). Changing \(t\) to \(1-t\) proves the polynomial identity
\(F(-d,d,-Z)=(-1)^h F(-d,d,Z)\).
At \(Z=0\) the integral is the mean of \(P_h(\cos\theta)\) on \([0,\pi]\).
The generating function factors as
\((1-ze^{i\theta})^{-1/2}(1-ze^{-i\theta})^{-1/2}\).
Averaging over a full circle gives the same mean and retains equal powers in the two factors. Thus
\[
 K:=F(-d,d,0)=
 \begin{cases}\bN^2/4^h,&h=2m,\\0,&h=2m+1.\end{cases}
\]
The terminating Dixon identity gives
\[
 U:=F(-d,-d,-d)=\sum_{k=0}^h(-1)^k\binom hk^3
 =\begin{cases}(-1)^m(3m)!/(m!)^3,&h=2m,\\0,&h=2m+1.\end{cases}
\]

\subsection*{Two transfer congruences}
The coefficient of \(Z^j\) in \(F(-d,d,Z)\) equals that in \(F(0,0,Z)\)
modulo \(p^2\), since \(F(-u,u,Z)\) is even in \(u\).
Thus \(A\equiv0\bmod p^2\) for odd \(h\) and \(L\equiv0\bmod p^2\) for even \(h\).
In (2) we have, modulo \(p^3\),
\[
 K\equiv T+(2A-B)d^2,\quad U\equiv T-3Ld+3(A+B)d^2,\quad
 J_h\equiv T-Ld+Ad^2.
\]
Eliminating the two remaining coefficients in each case gives
\begin{equation}
 \boxed{3J_h\equiv-T\ (h\text{ odd}),\qquad
 9J_h\equiv5T+3K+U\ (h\text{ even})\pmod {p^3}.}
\end{equation}
For \(p=4m+3\) we have \(1/4\equiv m+1\bmod p\), so
\(\G(1/4)^4\equiv(m!)^4\). Wilson's theorem gives \(h!^2\equiv1\bmod p\),
and \(m+1\equiv1/4\bmod p\). Hence
\(\bN^{-2}\equiv(m!)^4/16\bmod p\).
Since \(16^h\equiv1\bmod p\), (1) and (3) give the second branch.
\newpage
\head{03 \quad THE EVEN CASE}
\section*{3. Evaluation for \(p=4m+1\)}
Let \(H_j=\sum_{i=1}^j1/i\), \(S_j=\sum_{i=1}^j1/i^2\), \(E=E_{p-3}\).
Then \(S_h\equiv0\) and \(S_m\equiv4E\bmod p\).
The first follows by pairing terms in \(S_{p-1}\equiv\sum_{i=1}^{p-1}i^{p-3}\equiv0\bmod p\). For the latter, the exponential generating function
\(\sum_{j=0}^{p-1}(-1)^je^{(2j+1)t}=(1+e^{2pt})\operatorname{sech}(t)/2\)
gives \(E\equiv2\sum_{j=0}^{h-1}(-1)^j/(2j+1)^2\) by pairing.
Replacing \(2j+1\) by \(-2(h-j)\) gives \(E\equiv S_m/4-S_h/2\).

\textbf{First quotient.} Direct cancellation gives
\(U/K=2^{p-1}\prod_{i=m+1}^{h}(1-p/i)\).
Furthermore,
\[
 \prod_{i=1}^{h}(1-p/(2i))=2^{1-p}\prod_{i=1}^{h}(1-p/i).
\]
We use the logarithm on \(1+p\Z_p\). All factors and \(2^{p-1}\) lie in this group. Taking logarithms gives \(\log(2^{p-1})\equiv-pH_h/2\bmod p^3\)
since \(S_h\equiv0\bmod p\). Splitting \(H_h\) into even and odd terms and
writing the odd denominators as \(p-2i\) gives
\(H_h\equiv H_m-H_h/2+p S_m/4\bmod p^2\).
Consequently
\[
 \log(U/K)\equiv-pH_h/2-p(H_h-H_m)+p^2S_m/2
 \equiv p^2 E\pmod {p^3}.
\]
Thus \(U/K\equiv1+p^2E\bmod p^3\).

\textbf{Second quotient.} Write \(a=1/4,\ b=3m+1=a+3p/4\).
The integer values and reflection law of Morita's function give
\(U=-\G(b)\G(b-p)^3\), since \(1-(m+1)=b-p\) and the reflection sign at \(m+1\) is \((-1)^{m+1}\).
For \(u\in p\Z_p\), its shift law gives
\[
 R(u)=\frac{\G(b+u)}{\G(b)}
 =\frac{\G(1+u)}{\G(1)}\prod_{i=1}^{3m}(1+u/i).
\]
By [3, Theorem 14] and \(\G(1+u)\G(1-u)=\G(1)^2\), the logarithm of the first ratio is linear modulo \(p^3\). Hence
\(\log R(u)\equiv C u-S_{3m}u^2/2\bmod p^3\) for some \(C\).
In particular \(R(u)\in1+p\Z_p\). Since \(a=b-3p/4\), (1) gives
\(U/T\equiv R(-p)^3/R(-3p/4)^4\bmod p^3\).
Using \(S_{3m}\equiv-S_m\bmod p\) and cancelling the linear terms gives
\[
 \log(U/T)\equiv3\log R(-p)-4\log R(-3p/4)
 \equiv-3p^2 S_{3m}/8\equiv3p^2E/2\pmod{p^3}.
\]
Thus \(T/K\equiv(1+p^2E)/(1+3p^2E/2)\equiv1-p^2 E/2\bmod p^3\). Substitution into (3) gives
\(J_h/K\equiv1-p^2E/6\bmod p^3\). Multiplying by \(16^h K=2^{p-1}\bN^2\) completes the proof. \hfill\(\square\)

\newpage
\head{04 \quad THREE INDEPENDENT SHIFTS}
\section*{4. The three-parameter congruence}
The same calculation gives the full quadratic expansion (2).

\textbf{Theorem 2.} Let \(p\ge5\) be prime, \(d=p/2\), and \(x,y,z\in\Z_p\).
Write \(l=x+y+z\), \(q=x^2+y^2+z^2\), \(r=xy+yz+zx\) and \(e=p^2 E_{p-3}\).
For \(F\) as in Section 2 we have, modulo \(p^3\),
\[
\boxed{\displaystyle
 F(dx,dy,dz)\equiv
 \begin{cases}
 \dfrac{\bN^2}{4^h}\left(1+\dfrac{e}{6}(2q+r-3)\right),&p=4m+1,\\[6pt]
 -\dfrac{p^2}{\bN^2}\left(1+\dfrac{4l}{3}+r\right),&p=4m+3 .
 \end{cases}}
\]
The same formula holds if the upper summation limit is raised from \(h\) to \(p-1\).

\textit{Proof.} Put \(a_1=dL,\ a_2=d^2 A,\ b_2=d^2 B\). By (2) the value is
\(T+a_1l+a_2q+b_2r\) modulo \(p^3\).
When \(h\) is odd, \(a_2\equiv0\) and \(K=U=0\). The equations in Section 2 give \(b_2\equiv T\) and \(a_1\equiv4T/3\). Also \(T\equiv-p^2/\bN^2\) by (1) and Wilson's theorem as above.

When \(h\) is even, \(a_1\equiv0\). The equations for \(K,U\) give
\[
 2a_2-b_2\equiv K-T,\qquad 3(a_2+b_2)\equiv U-T .
\]
Using \(T/K\equiv1-e/2\) and \(U/K\equiv1+e\) from Section 3 yields
\(a_2\equiv Ke/3,\ b_2\equiv Ke/6\). Finally, for \(h<k<p\) each upper rising factorial contains a factor \(1/2+h+dx=d(1+x)\) or its analogue for \(y,z\), whereas \(k!\) is a unit. \hfill\(\square\)

\textbf{Corollary 3.} Let \(S_n=\sum_{k=0}^n\binom nk^2\binom{2k}k4^{-k}\), so \(S_n=g_n(1/4)\) in Zhi-Wei Sun's notation [7] and \(4^nS_n\) is OEIS A186375 [8]. Put \(C=\bN^2/4^h\), \(W=p^2/\bN^2\). The following values are taken modulo \(p^3\).
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
\((x,y,z)\)& \(F(dx,dy,dz)\)& \(p=4m+1\)& \(p=4m+3\)\\
\midrule
\((0,0,0)\)& \(T\)&\(C(1-e/2)\)&\(-W\)\\
\((-1,1,0)\)& \(K\)&\(C\)&\(0\)\\
\((-1,-1,-1)\)& \(U\)&\(C(1+e)\)&\(0\)\\
\midrule
\((-1,0,0)\)& \(J_h\)&\(C(1-e/6)\)&\(W/3\)\\
\((-1,-1,0)\)& \(S_h\)&\(C(1+e/3)\)&\(2W/3\)\\
\bottomrule
\end{tabular}
\end{center}
\textit{Proof.} The first three rows record inputs from Sections 1--3. The last two follow by substitution in Theorem 2, using \((-h)_k/k!=(-1)^k\binom hk\). \hfill\(\square\)

\newpage
\head{05 \quad ALTERNATIVE DEDUCTION}
\subsection*{Alternative deduction from Pan, Tauraso and Wang}
The direct proof above is independent of [9]. We now derive Theorems 1 and 2 from the two one-parameter congruences in [9, Theorems 5.1 and 6.1]. Work modulo \(p^3\). Put \(P(t)=F(dt,dt,dt)\) and \(Q(t)=F(dt,-dt,0)\). By the tail observation above we may truncate at \(p-1\). In [9] take \(\alpha=1/2+dt\), so \(\langle-\alpha\rangle_p=h\) and \(\alpha_p^*=(1+t)/2\).

Theorem 6.1 of [9] gives \(Q(0)=T\) in the form (1), by gamma reflection. Indeed, its common quotient at \(t=0\) is \(\G(1/2)^2/\G(3/4)^4=(-1)^{h+1}\G(1/4)^4\), multiplied by \(1\) for even \(h\) and \(-p^2/16\) for odd \(h\). The value \(Q(1)=K\) is the exact Legendre mean from Section 2. We also have \(P(0)=T\) and \(P(-1)=U\) by Dixon's identity.

For odd \(h\), [9, Theorem 5.1] expresses \(P(t)\) as
\[
 \tfrac12 p^2\alpha_p^*(1-3\alpha_p^*)g_p(\alpha),
\]
where the gamma quotient \(g_p(\alpha)\) of [9] is constant modulo \(p\) on this residue class. The factors \(\alpha_p^*(1-3\alpha_p^*)\) at \(t=0,1\) are \(-1/4,-2\), respectively. Thus \(P(1)\equiv8T\).

For even \(h\), [9, Theorem 5.1] gives \(P(t)\equiv2g_p(\alpha)\). Applying the gamma shift and reflection identities to that quotient gives
\[
 2g_p(1/2+u)=-\G(1/4+u/2)^3\G(1/4-3u/2),\qquad u=dt.
\]
Indeed the two shifts contribute \((\alpha/2)/\alpha=1/2\), the reflection sign at \(\alpha\) is \((-1)^{h+1}=-1\), and the other reflection sign is squared. By [3, Theorem 14] the logarithm of \(\G(1/4+v)/\G(1/4)\) is linear plus quadratic in \(v\in p\Z_p\) modulo \(p^3\). Since \(3(u/2)-3u/2=0\), the displayed product is even in \(u\) modulo \(p^3\). Hence \(P(1)\equiv P(-1)=U\).

By symmetry and (2),
\[
 P(t)\equiv T+3a_1t+3(a_2+b_2)t^2,\qquad Q(t)\equiv T+(2a_2-b_2)t^2.
\]
It follows that
\[
 a_1\equiv\frac{P(1)-U}{6},\qquad
 a_2+b_2\equiv\frac{P(1)+U-2T}{6},\qquad
 2a_2-b_2\equiv K-T .
\]
The determinant of the last two equations in \(a_2,b_2\) is \(-3\), a unit.
For odd \(h\), using \(K=U=0\) gives \((a_1,a_2,b_2)\equiv(4T/3,0,T)\).
For even \(h\), use the conversions \(T/K\equiv1-e/2\) and \(U/K\equiv1+e\) in Section 3, which only require (1) and the gamma and factorial calculations there. This gives \((a_1,a_2,b_2)\equiv(0,Ke/3,Ke/6)\).
Substitution into (2) now yields Theorem 2, and the point \((-1,0,0)\) yields Theorem 1. This deduction does not use the parity argument for the Taylor coefficients in Section 2.
\newpage
\head{06 \quad HANKEL DETERMINANTS}
\section*{5. A consequence for Euler numbers}
Set \(\mu_j=(j+1)E_j/2^j\) and \(D_n=\det(\mu_{i+j})_{0\le i,j<n}\), with \(D_0=1\).
These are the moments of level \(s=1\) in [6], where the associated continued fraction is studied. Normalize \(v_p\) by \(v_p(p)=1\).

\textbf{Corollary 4.} For every prime \(p\ge5\),
\[
 v_p(D_{p-1})=v_p(D_p)=
 \begin{cases}0,&p\equiv1\pmod4,\\2,&p\equiv3\pmod4.\end{cases}
\]
\textit{Proof.} Write \(c_j=\mu_{2j}\), \(\Delta_N=\det(c_{i+j})_{0\le i,j<N}\) and
\(\Delta'_N=\det(c_{i+j+1})_{0\le i,j<N}\). Since odd moments vanish, ordering both rows and columns by parity gives
\(D_{2N}=\Delta_N\Delta'_N\) and \(D_{2N+1}=\Delta_{N+1}\Delta'_N\).

By Dilcher and Jiu [5, (3.22)--(3.24)], the monic orthogonal polynomials for \(c_j\) satisfy
\[
 Q_{n+1}(y)=(y+2n^2+2n+3/4)Q_n(y)-n^4Q_{n-1}(y),
 \quad Q_0=1,\quad Q_1=y+3/4.
\]
The squared norms are \((n!)^4\), since the initial norm is one and consecutive norms have ratio \(n^4\). Thus \(\Delta_N=\prod_{j=0}^{N-1}(j!)^4\). Expanding the determinantal formula for \(Q_N(0)\) along its last row gives \(\Delta'_N=(-1)^N \Delta_NQ_N(0)\).
The recurrence for \(G_n\) in [4, pp.~875--876] gives
\[
 (n+1)^2J_{n+1}=(2n^2+2n+3/4)J_n-n^2J_{n-1}.
\]
As \(J_0=1\) and \(J_1=3/4\), comparison gives \(Q_N(0)=(N!)^2J_N\). Hence
\[
 D_{2N}=(-1)^N(N!)^2J_N\prod_{j=0}^{N-1}(j!)^8,\qquad
 D_{2N+1}=(N!)^4D_{2N}.
\]
At \(N=h\) all factorials and \(16^h\) are units. Theorem 1 gives the stated valuations, since \(\bN\) is also a unit. \hfill\(\square\)

{\small
\textbf{Computational check.} The accompanying Python script checks Theorem 1, Corollary 3 and 30 specializations of Theorem 2 for all 301 primes from 5 through 2000. It verifies the two-line interpolation for these primes and both determinant identities for indices 1 through 20.

\textbf{AI disclosure.} ChatGPT was used extensively to develop the arguments, draft the manuscript, locate references and write and test the verification code.

\textbf{References}\par
[1] Z.-H. Sun, \textit{New congruences involving Apéry-like numbers}, \href{https://arxiv.org/abs/2004.07172}{arXiv:2004.07172v2} (2020).

[2] Z.-H. Sun, \textit{Generalizations of the Christoffel--Darboux formula and congruences involving Apéry-like numbers}, \href{https://arxiv.org/abs/2608.13192}{arXiv:2608.13192} (2026).

[3] L. Long and R. Ramakrishna, \textit{Some supercongruences occurring in truncated hypergeometric series}, \href{https://doi.org/10.1016/j.aim.2015.11.043}{Adv. Math. \textbf{290} (2016), 773--808}. Theorem numbers follow \href{https://arxiv.org/abs/1403.5232}{arXiv:1403.5232}.

[4] Z.-H. Sun, \textit{Congruences for certain families of Apéry-like sequences}, \href{https://doi.org/10.21136/CMJ.2022.0224-21}{Czechoslovak Math. J. \textbf{72} (2022), 875--912}.

[5] K. Dilcher and L. Jiu, \textit{Hankel determinants of shifted sequences of Bernoulli and Euler numbers}, \href{https://doi.org/10.55016/ojs/cdm.v18i2.73995}{Contrib. Discrete Math. \textbf{18} (2023), no.~2, 146--175}.

[6] S. Zhanakhmetov, \textit{Non-holonomicity of continued fraction coefficients for binomially weighted Euler numbers}, \href{https://hexagonmath.org/pdf/2612.07923v1}{Hexagon 2612.07923v1} (2026).

[7] Z.-W. Sun, \textit{Congruences involving \(g_n(x)=\sum_{k=0}^n\binom nk^2\binom{2k}k x^k\)}, \href{https://arxiv.org/abs/1407.0967}{arXiv:1407.0967}.

[8] OEIS Foundation Inc., \textit{The On-Line Encyclopedia of Integer Sequences}, \href{https://oeis.org/A186375}{A186375}.

[9] H. Pan, R. Tauraso and C. Wang, \textit{A local-global theorem for \(p\)-adic supercongruences}, \href{https://doi.org/10.1515/crelle-2022-0032}{J. Reine Angew. Math. \textbf{790} (2022)}. Numbering follows \href{https://arxiv.org/abs/1909.08183}{arXiv:1909.08183v3}.}
\end{document}